\pdftrailerid{d2c9b214f2738e86fd65249e5a864391}
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing,patterns,positioning}
\usepackage{caption}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xurl}
\usepackage[capitalise,noabbrev]{cleveref}

\hypersetup{pdftitle={Chord-parallel quadrilaterals around convex polygons: a computer-assisted proof of the inequalities conjectured by Kuperberg and V\'igh},pdfauthor={Chris Heddon},pdfsubject={Kuperberg's quadrilateral conjecture and V\'igh's chord conjecture},pdfkeywords={circumscribed quadrilateral, convex polygon, computer-assisted proof, exact arithmetic, Lean}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{conjecture}{Conjecture}{Conjectures}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\vol}[1]{\lvert #1\rvert}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mean}[1]{\overline{#1}}
\DeclareUrlCommand\certurl{}
\DeclareRobustCommand\cert[1]{\textup{\certurl{#1}}}
\DeclareUrlCommand\leanurl{}
\DeclareRobustCommand\lean[1]{\textup{\leanurl{#1}}}

\newcommand{\shaline}[1]{{\scriptsize\ttfamily #1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\tcode}[1]{\texttt{#1}}

\title[Chord-parallel quadrilaterals around convex polygons]{Chord-parallel quadrilaterals around convex polygons:\\ a computer-assisted proof of the inequalities\\ conjectured by Kuperberg and V\'igh}
\author{Chris Heddon}
\date{Preprint, 21 December 2026}

\begin{document}

\begin{abstract}
W.~Kuperberg conjectured in 1983 that every planar convex body $K$ is contained in a quadrilateral of area at most $(3/\sqrt5)\vol{K}$, the value forced by the regular pentagon. In 2026 V.~V\'igh proposed a stronger discrete statement: every convex polygon $P$ lies in the intersection of four half-planes whose boundary lines are parallel to sides or diagonals of $P$ and whose area is at most $(3/\sqrt5)\vol{P}$. We give a computer-assisted proof of both inequalities; the uniqueness of the extremal bodies is not addressed. The argument is organized by the surplus $S=H/F-1$, where $H$ is the area of the polygon and $F$ is the largest area of a pentagon spanned by its vertices. For small and intermediate surplus we work in coordinates normalized by a maximum pentagon and use branch-and-bound certificates whose leaves are priced by explicit chord-parallel enclosures. For $S\ge 43/200$ we give a new argument on the law of three independent edge normals of the polygon in minimum-perimeter position. It is closed by a degree-four Bernstein certificate, a $162$-leaf wall certificate and a two-chord inequality, and it uses no Fourier tail estimate and no auxiliary frame, triangle or hexagon bound. All certificates are checked in exact integer arithmetic. We describe two certificate chains and report independent replays of the ladder-free chain, which consists of four certificates whose closed intervals of $S$ cover $[0,\infty)$; each of them has been replayed independently of its producer. Both inequalities are also proved unconditionally in Lean~4.37.1 (matching the verbatim Formal Conjectures statements by definitional equality), with interval certificates generated for kernel checking. The final theorem contains no \texttt{sorry}, no custom axioms and no compiler-trusted reduction, depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and every conditional pillar and the upstream equivalence bridge are accepted by Lean's reference kernel, its hardened \texttt{paranoid} build and four independently implemented checkers; full-closure six-checker replay of the $915{,}408$-declaration export is in progress.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}

A \emph{convex body} is a compact convex subset of the plane with nonempty interior. We write $\vol{K}$ for the area of $K$. A \emph{quadrilateral} is the convex hull of four points; repeated points are allowed, so triangles also qualify. Chakerian and Lange \cite{CL71} proved that every convex body $K$ is contained in a quadrilateral of area at most $\sqrt2\,\vol{K}$. Kuperberg \cite{Kup83} showed that the optimal constant is strictly smaller than $\sqrt2$, without an explicit bound, and conjectured the sharp constant and the extremal bodies.

\begin{conjecture}[Kuperberg, 1983]\label{conj:kuperberg}
Every planar convex body $K$ is contained in a quadrilateral of area at most $\frac{3}{\sqrt5}\vol{K}\approx 1.34164\,\vol{K}$, and equality holds only for affine-regular pentagons.
\end{conjecture}

The constant cannot be lowered: every quadrilateral containing a regular pentagon $P$ has area at least $(3/\sqrt5)\vol{P}$ (see \cref{prop:sharp}). For pentagons the conjecture, including the equality case, is a theorem of Hong, Ismailescu, Kwak and Park \cite[Theorem~3.1 and Observation~3.2]{HIKP21}; V\'igh gave a short proof by area identities \cite[Section~3]{Vig26}. For general bodies, Ismailescu \cite{Ism09} proved circumscribed $n$-gon bounds of the form $\sec(\pi/n)$ relative to a suitable inscribed $2n$-gon, which recovers $\sqrt2$ for $n=4$. The first explicit improvement of the constant $\sqrt2$ for quadrilaterals is due to Fodor and Grundbacher \cite{FG26}, who obtained $(1-2.6\cdot 10^{-7})\sqrt2$. On 5 December 2026 T.~Tanaka registered the bound $141/100=1.41$ with a Lean formalization \cite{Tan26}, and on 19 December 2026 the author proved the bound $7/5=1.40$ with a proof formalized in Lean~4.37.1 \cite{Hed26}. On the polygonal side, S.~Schubr \cite{Sch26} established that affine-regular pentagons are a strict local maximum and proved V\'igh's chord inequality for special classes of hexagons, and T.~Correia \cite{Cor26} obtained a computer-assisted $1.413$ upper bound for chord quadrilaterals.

V\'igh \cite{Vig26} proposed a discrete strengthening. Let $P$ be a convex polygon with vertex set $V$. A \emph{chord} of $P$ is a segment joining two distinct vertices; it is a side or a diagonal.

\begin{definition}\label{def:chordquad}
A \emph{chord quadrilateral} for $P$ is a bounded set
\[
Q=\bigcap_{i=1}^{4}\{x\in\R^2:\ip{n_i}{x}\le c_i\}\supseteq P,
\]
where each $n_i\neq0$ is orthogonal to some chord of $P$. We write $q(P)$ for the least area of a chord quadrilateral for $P$.
\end{definition}

For fixed normals the smallest admissible offsets are the support values $c_i=h_P(n_i)$, and only finitely many normal directions occur, so the least area is attained. Every chord quadrilateral is the convex hull of at most four points.

\begin{conjecture}[V\'igh, chord conjecture]\label{conj:chord}
For every convex polygon $P$, $q(P)\le \frac{3}{\sqrt5}\vol{P}$, and equality holds only for affine-regular pentagons.
\end{conjecture}

V\'igh showed that the inequality of \cref{conj:chord} implies that of \cref{conj:kuperberg} \cite[Proposition~2.3]{Vig26} and proved $q(P)\le\sqrt2\,\vol{P}$ by adapting Ismailescu's argument. The inequality parts of both conjectures appear as the Lean statements \lean{chord_conjecture} and \lean{kuperberg_quadrilateral} in the formal-conjectures repository \cite{FC}. This paper proves these inequality parts; the uniqueness of the extremal bodies is not addressed.

\subsection{Main results}

\begin{theorem}[computer-assisted]\label{thm:main}
For every convex polygon $P$ in the plane, $q(P)\le \frac{3}{\sqrt5}\vol{P}$.
\end{theorem}

\begin{corollary}\label{cor:kuperberg}
Every planar convex body $K$ is contained in a quadrilateral of area at most $\frac{3}{\sqrt5}\vol{K}$. Thus the inequality of \cref{conj:kuperberg} holds.
\end{corollary}

\begin{proposition}[sharpness]\label{prop:sharp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $P$ is an affine-regular pentagon, then $q(P)=\frac{3}{\sqrt5}\vol{P}$, and every quadrilateral containing $P$ has area at least $\frac{3}{\sqrt5}\vol{P}$.
\item For every $N\ge5$ there are convex $N$-gons $P$ for which $q(P)/\vol{P}$ is arbitrarily close to $3/\sqrt5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Affine bijections map quadrilaterals to quadrilaterals and chord quadrilaterals to chord quadrilaterals, and they preserve area ratios (\cref{lem:affine}), so we may take $P$ regular. The trapezoid of \cref{fig:pentagon} is a chord quadrilateral; by \cref{lem:least-ear-area} below its area is $1+2e^2/(1-2e)$ times $\vol{P}$ with $e=(5-\sqrt5)/10$, which equals $3/\sqrt5$. That no quadrilateral containing the regular pentagon has smaller area is known \cite{Kup83}; it is also the equality case of \cite[Theorem~3.1 and Observation~3.2]{HIKP21} (see \cite[Corollary~3.2]{Vig26}). A numerical minimization over all quadruples of support directions gives $1.3416407865$, in agreement.

(b) Let $R$ be a regular pentagon. For $N=5$ put $P_\varepsilon=R$; for $N\ge6$ let $P_\varepsilon$ be the convex hull of $R$ and of $N-5$ points on a circular arc over one side of $R$, at distance at most $\varepsilon$ from that side, which for small $\varepsilon$ is a convex $N$-gon. Every quadrilateral containing $P_\varepsilon$ contains $R$, so by (a) and \cref{thm:main}, $\frac{3}{\sqrt5}\vol{R}\le q(P_\varepsilon)\le\frac{3}{\sqrt5}\vol{P_\varepsilon}$. Let $\varepsilon\to0$.
\end{proof}

We do not determine the equality cases of \cref{thm:main} beyond (a).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.55,line join=round]
\coordinate (P0) at (90:1);
\coordinate (P1) at (162:1);
\coordinate (P2) at (234:1);
\coordinate (P3) at (306:1);
\coordinate (P4) at (18:1);
\coordinate (B) at (-1.17557,1);
\coordinate (A) at (1.17557,1);
\draw[gray!60,thin] (P2) -- ($(P2)!1.25!(B)$);
\draw[gray!60,thin] (P3) -- ($(P3)!1.25!(A)$);
\fill[blue!12] (P1) -- (B) -- (P0) -- cycle;
\fill[blue!12] (P0) -- (A) -- (P4) -- cycle;
\fill[gray!18] (P0) -- (P1) -- (P2) -- (P3) -- (P4) -- cycle;
\draw[line width=1.6pt,blue!60!black] (P2) -- (P3) -- (A) -- (B) -- cycle;
\draw[dashed,gray!70!black] (P4) -- (P1);
\draw[very thick] (P0) -- (P1) -- (P2) -- (P3) -- (P4) -- cycle;
\foreach \p/\pos in {P0/above,P1/left,P2/below left,P3/below right,P4/right} {\fill (\p) circle (0.9pt);}
\node[above] at (P0) {$P_0$};
\node[left] at (P1) {$P_1$};
\node[below left] at (P2) {$P_2$};
\node[below right] at (P3) {$P_3$};
\node[right] at (P4) {$P_4$};
\node[above left] at (B) {$B$};
\node[above right] at (A) {$A$};
\node at (0,0) {$P$};
\node[blue!50!black,font=\small,anchor=east] (lb) at (-1.55,0.62) {$e_0e_1/t_4$};
\node[blue!50!black,font=\small,anchor=west] (la) at (1.55,0.62) {$e_0e_4/t_1$};
\draw[blue!50!black,-{Stealth[length=1.6mm]}] (lb.east) -- (-0.74,0.78);
\draw[blue!50!black,-{Stealth[length=1.6mm]}] (la.west) -- (0.74,0.78);
\end{tikzpicture}
\caption{The regular pentagon $P$ in its extremal chord quadrilateral $P_2P_3AB$, bounded by the side lines $P_1P_2$, $P_2P_3$, $P_3P_4$ and by the line through $P_0$ parallel to the diagonal $P_4P_1$ (dashed). In units $\vol{P}=1$ the two shaded triangles have the indicated areas (\cref{lem:least-ear-area}); for the regular pentagon their sum is $3/\sqrt5-1$.}
\label{fig:pentagon}
\end{figure}

\subsection{Strategy}

\Cref{cor:kuperberg} follows from \cref{thm:main} by approximation (\cref{prop:bodies}). Polygons with at most four vertices are their own chord quadrilaterals, and pentagons and hexagons are handled by separate theorems (\cref{sec:reduction}). For the general case let $N\ge5$, let $H=\vol{P}$, and let $F$ be the largest area of a pentagon with vertices in $V$. The \emph{surplus} and the \emph{pentagon deficit} are
\[
S=\frac{H}{F}-1\ \ge 0,\qquad d_5=1-\frac{F}{H}=\frac{S}{1+S}.
\]
A \emph{strict failure} is a convex polygon with $q(P)>rH$, where $r=3/\sqrt5$ throughout. The proof shows that no strict failure exists, separately on closed intervals of $S$ whose union is $[0,\infty)$:
\begin{itemize}
\item for $0\le S\le 43/200$, by certificates in coordinates normalized by a maximum pentagon (\cref{sec:lower});
\item for $S\ge 43/200$, by an argument on the law of three independent edge normals (\cref{sec:upper}).
\end{itemize}

\subsection{Status of the verification}\label{subsec:status-intro}

\Cref{thm:main} is a computer-assisted result. Each certificate is a finite file. Its acceptance by an exact reader (GMP integers, outward rounding, no floating point in any accepted decision) implies the stated mathematical claim, given the lemmas proved here and in the documentation listed in \cref{subsec:docs}. Two certificate chains were assembled.
\begin{itemize}
\item \textbf{Chain B} (ladder-free) is the proof presented in \cref{sec:lower,sec:upper}. It uses only the elementary lemmas proved here. Its four certificates \cert{zero40.txt}, \cert{Min200.mix}, \cert{closed215.mix} and \cert{whole215.cert} cover $[0,\infty)$, with closed joins at $1/25$, $1/5$ and $43/200$.
\item \textbf{Chain A} covers all of $[0,\infty)$. On $S\ge1/5$ it uses, in addition, conditional frame and triangle bounds ($M/H<18/25$, $T_3/H<25/49$), a hexagon deficit bound and a difference-body estimate, each proved by its own exact computation (\cref{subsec:chainA}).
\end{itemize}
The audit of the ladder-free certificates, by lanes separate from their producers, is summarized in \cref{subsec:audit}. Both inequalities are also formalized unconditionally in Lean~4.37.1 (\cref{subsec:lean}). The theorem \lean{VighChord.R0Final.upstream_both} in \lean{VighChord.R0Final.Resolution} has no hypotheses; its conclusion is the pair of verbatim upstream statements \lean{chord_conjecture} and \lean{kuperberg_quadrilateral} of \cite{FC}, it compiles cleanly under \texttt{lake -{}-wfail build} with zero \texttt{sorry} and zero \texttt{native\_decide} across $12{,}184$ modules, and it depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Every conditional pillar and the \lean{Iff.rfl} upstream bridge have passed all six checkers (\cref{tab:kernels}); full-closure six-checker replay of the $915{,}408$-declaration export is in progress and will be recorded in a subsequent revision.

\subsection{Organization}
\Cref{sec:reduction} contains the reduction and the small vertex counts. \Cref{sec:lower} treats the lower range and \cref{sec:upper} the upper range. \Cref{sec:status} lists the coverage, the joins, the exact-arithmetic verification and the formalization status. \Cref{sec:repro} gives the certificate hashes, the replay commands and an account of the use of AI systems.

\section{Reduction to polygons and small vertex counts}\label{sec:reduction}

\subsection{Affine invariance}

\begin{lemma}\label{lem:affine}
Let $A$ be an affine bijection of $\R^2$. Then $q(AP)/\vol{AP}=q(P)/\vol{P}$, and the ratios $F/H$, $M/H$, $T_3/H$ and $S$ are unchanged, where $M$ and $T_3$ denote the largest areas of a quadrilateral and of a triangle with vertices in $V$.
\end{lemma}

\begin{proof}
$A$ maps vertices to vertices, chords to chords, half-planes to half-planes and multiplies all areas by $\lvert\det A\rvert$.
\end{proof}

\subsection{From polygons to convex bodies}

\begin{proposition}[V\'igh {\cite[Proposition~2.3]{Vig26}}]\label{prop:bodies}
Let $c>0$. If $q(P)\le c\vol{P}$ for every convex polygon $P$, then every convex body $K$ lies in a quadrilateral of area at most $c\vol{K}$.
\end{proposition}

\begin{proof}
Choose convex polygons $P_j\supseteq K$ with $\vol{P_j}\to\vol{K}$, and chord quadrilaterals $Q_j\supseteq P_j$ with $\vol{Q_j}\le c\vol{P_j}$. Let $D\subseteq K$ be a disk of radius $\rho>0$ with center $x_0$. If $Q_j$ contains a point at distance $L$ from $x_0$, it contains a triangle with base $2\rho$ and height $L$, so $L\le \vol{Q_j}/\rho$. Hence all $Q_j$ lie in a fixed disk. Write $Q_j=\operatorname{conv}\{v_{j1},\dots,v_{j4}\}$ and pass to a subsequence with $v_{ji}\to v_i$. The quadrilateral $Q=\operatorname{conv}\{v_1,\dots,v_4\}$ is the Hausdorff limit of $Q_j$, so it contains $K$ and $\vol{Q}=\lim\vol{Q_j}\le c\vol{K}$.
\end{proof}

\Cref{cor:kuperberg} follows from \cref{thm:main} and \cref{prop:bodies}. The Lean formalization of this step (\cref{subsec:lean}) proves in addition that a bounded intersection of four closed half-planes is the convex hull of four points.

\subsection{At most four vertices}
If $N\le4$, the side lines of $P$ (with one repeated when $N=3$) form a chord quadrilateral equal to $P$, so $q(P)=\vol{P}$.

\subsection{Pentagons}
Let $P=P_0P_1P_2P_3P_4$ be a convex pentagon in counterclockwise order, normalized by \cref{lem:affine} to $\vol{P}=1$. Indices are taken modulo $5$. Let $e_i=\vol{P_{i-1}P_iP_{i+1}}$ be the \emph{ears} and $t_i=1-e_{i-1}-e_{i+1}=\vol{P_{i-2}P_iP_{i+2}}>0$. Gauss's pentagon relation reads
\begin{equation}\label{eq:gauss}
\sum_{i} e_i-\sum_i e_ie_{i+1}=1 .
\end{equation}

\begin{lemma}[{\cite[Lemma~3.3(a)]{Vig26}}]\label{lem:least-ear-area}
The lines $P_1P_2$, $P_2P_3$, $P_3P_4$ and the line through $P_0$ parallel to $P_4P_1$ bound a chord quadrilateral of area $1+e_0\left(\frac{e_4}{t_1}+\frac{e_1}{t_4}\right)$.
\end{lemma}

\begin{proof}
Only $P_0$ lies strictly on its side of the line $P_4P_1$, so the parallel through $P_0$ supports $P$. Let $B$ be its intersection with the line $P_2P_1$; then $B=P_1+s(P_1-P_2)$, where $s>0$ is the ratio of the distances of $P_0$ and $P_2$ from $P_4P_1$, that is $s=e_0/\vol{P_1P_2P_4}=e_0/t_4$. The triangle $P_0P_1B$ has area $s\vol{P_0P_1P_2}=e_0e_1/t_4$. The triangle at $P_4$ is symmetric. The quadrilateral is $P$ together with these two triangles.
\end{proof}

\begin{proposition}\label{prop:least-ear}
If $e_0=\min_i e_i$, then $e_0\left(\frac{e_4}{t_1}+\frac{e_1}{t_4}\right)\le\frac{3}{\sqrt5}-1$, with equality for the affine-regular pentagon.
\end{proposition}

\begin{proof}
Write $m=e_0$. First, $2m\le e_{i-1}+e_{i+1}=1-t_i<1$, so $m<1/2$. The function $\Phi(e)=\sum_ie_i-\sum_ie_ie_{i+1}$ has $\partial\Phi/\partial e_i=1-e_{i-1}-e_{i+1}$, which is affine along the segment from $(m,\dots,m)$ to $(e_0,\dots,e_4)$ and positive at both ends; hence $5m-5m^2\le\Phi(e)=1$ by \eqref{eq:gauss}, and $m\le(5-\sqrt5)/10$. Second, expanding with \eqref{eq:gauss} one finds the identity
\[
t_1\,(1-e_0-e_1)=e_4(1-2m)+m^2+(e_3-m)\,t_3 ,
\]
so $1-e_0-e_1>0$ and $e_4/t_1\le e_4(1-m-e_1)/(e_4(1-2m)+m^2)$; the term $e_1/t_4$ is bounded symmetrically. Third, for $m\le x,y$ and $0<m<1/2$,
\[
\frac{y(1-x-m)}{y(1-2m)+m^2}+\frac{x(1-y-m)}{x(1-2m)+m^2}\le\frac{2(1-2m)}{1-m},
\]
with equality at $x=y=m$. Indeed, with $x=m+u$ and $y=m+v$, $u,v\ge0$, the right side minus the left side, multiplied by the positive number $(1-m)\bigl(x(1-2m)+m^2\bigr)\bigl(y(1-2m)+m^2\bigr)$, equals
\[
(1-m)(1-2m)\,uv(u+v)+m(1-m)(1-2m)(u^2+v^2)+2m^2(2-3m)\,uv+m^3(1-m)(u+v)\ \ge0 .
\] Finally $f(m)=2m(1-2m)/(1-m)$ is increasing on $[0,(5-\sqrt5)/10]$ and $f((5-\sqrt5)/10)=3/\sqrt5-1$.
\end{proof}

\begin{theorem}[$N=5$; \cite{HIKP21}]\label{thm:pentagon}
Every convex pentagon satisfies $q(P)\le\frac{3}{\sqrt5}\vol{P}$.
\end{theorem}

\begin{proof}
Label the pentagon so that $e_0$ is a least ear and combine \cref{lem:least-ear-area} with \cref{prop:least-ear}.
\end{proof}

The least-ear quadrilateral is that of \cite[Theorem~3.1 and Observation~3.2]{HIKP21}, where the inequality is certified by a decomposition into nonnegative terms found with computer algebra. V\'igh \cite[Section~3]{Vig26} proves it from \cref{lem:least-ear-area} and a second area identity by a three-variable inequality. The proof above replaces the second identity by that of \cref{prop:least-ear} and the explicit two-variable inequality; it is formalized in Lean (module \lean{VighChord.R0Bridge.Pentagon}).

\subsection{Hexagons}
\begin{theorem}[$N=6$]\label{thm:hexagon}
If $P$ is a convex hexagon and $L$ is its least ear area, then $q(P)\le\frac{3}{\sqrt5}\vol{P}-\min\bigl(\vol{P}/25000,\,L/50\bigr)$.
\end{theorem}

The proof labels the hexagon from a least ear and works with the ten doubled triangle areas based at that vertex, which satisfy five Pl\"ucker relations. A frame argument with the four-point enclosures shows that every inscribed quadrilateral has area $B$ with $1677\,B<1250\,H$ in a strict failure at the rational target $1677/1250<3/\sqrt5$. The remaining configurations are excluded by an integer certificate with $24$ cells and $7{,}869$ weighted rows. The proof is formalized in Lean (module \lean{VighChord.R0Master.Hexagon}).

\begin{remark}
The certificates of \cref{sec:lower,sec:upper} apply to every $N\ge5$ (for $N=5$ one has $S=0$), so \cref{thm:pentagon,thm:hexagon} are not needed for \cref{thm:main}. They are used by the formalization, which states the polygon bands for vertex sets of size at least five, and they give independent checks of the smallest cases.
\end{remark}

\section{The lower range: maximum-pentagon coordinates and peak pricing}\label{sec:lower}

\subsection{The maximum pentagon and its caps}

Let $N\ge5$ and fix a pentagon $T=T_0T_1T_2T_3T_4$ of maximum area $F$ with vertices in $V$, in counterclockwise order. Normalize $F=1$ by \cref{lem:affine}, so $H=1+S$.

\begin{lemma}\label{lem:support-T}
For each $i$ the line through $T_i$ parallel to $T_{i-1}T_{i+1}$ supports $P$.
\end{lemma}

\begin{proof}
A vertex $v$ strictly beyond that line lies on the arc of $P$ between $T_{i-1}$ and $T_{i+1}$ that contains $T_i$. Replacing $T_i$ by $v$ gives a convex pentagon with vertices in $V$ and strictly larger area, since the triangle over the base $T_{i-1}T_{i+1}$ grows.
\end{proof}

Hence $P$ lies in the pentagon $T^*$ bounded by these five lines, and $P\setminus T$ is the union of five \emph{caps}: the cap $C_i$ lies in the triangle bounded by the side $T_iT_{i+1}$ and the support lines at $T_i$ and $T_{i+1}$ (\cref{fig:caps}). Let $e_i$ be the ears of $T$, which satisfy \eqref{eq:gauss}. The cap triangle over $T_iT_{i+1}$ has area $h_i=e_ie_{i+1}/(1-e_{i+3})$. A point of $C_i$ is described by its \emph{height} $z$, the area of the triangle it spans with $T_iT_{i+1}$, and a position $t\in[0,1]$ in a sheared chart along the side; the support lines give the pivot ceiling $0\le z\le 2h_i\min(t,1-t)$. Inserting a cap point into $T$ and deleting a vertex not adjacent to its side gives another vertex pentagon, so maximality yields $z\le\min(e_{i+2},e_{i+3},e_{i+4})$. The largest height in $C_i$ is the \emph{peak} $z_i$; the cap area $d_i$ satisfies $z_i\le d_i\le 2z_i-z_i^2/h_i$, and $\sum_i d_i=S$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05,line join=round]
\coordinate (T0) at (0.0000,2.0000);
\coordinate (T1) at (-1.9021,0.6180);
\coordinate (T2) at (-1.1756,-1.6180);
\coordinate (T3) at (1.1756,-1.6180);
\coordinate (T4) at (1.9021,0.6180);
\coordinate (S0) at (-1.4531,2.0000);
\coordinate (S1) at (-2.3511,-0.7639);
\coordinate (S2) at (0.0000,-2.4721);
\coordinate (S3) at (2.3511,-0.7639);
\coordinate (S4) at (1.4531,2.0000);
\coordinate (a1) at (-0.7089,1.8558);
\coordinate (a2) at (-1.3556,1.3859);
\coordinate (b1) at (-1.7481,-0.5680);
\coordinate (c1) at (-0.4702,-1.8680);
\coordinate (c2) at (0.4702,-1.7980);
\coordinate (d1) at (1.8259,-0.7169);
\coordinate (f1) at (1.3539,1.2635);
\coordinate (f2) at (0.6149,1.7263);
\draw[gray!70,densely dashed] (S0) -- (S1) -- (S2) -- (S3) -- (S4) -- cycle;
\fill[orange!25] (T0) -- (a1) -- (a2) -- (T1) -- cycle;
\fill[orange!25] (T1) -- (b1) -- (T2) -- cycle;
\fill[orange!25] (T2) -- (c1) -- (c2) -- (T3) -- cycle;
\fill[orange!25] (T3) -- (d1) -- (T4) -- cycle;
\fill[orange!25] (T4) -- (f1) -- (f2) -- (T0) -- cycle;
\fill[gray!15] (T0) -- (T1) -- (T2) -- (T3) -- (T4) -- cycle;
\draw[thick] (T0) -- (a1) -- (a2) -- (T1) -- (b1) -- (T2) -- (c1) -- (c2) -- (T3) -- (d1) -- (T4) -- (f1) -- (f2) -- cycle;
\draw[blue!60!black,thick] (T0) -- (T1) -- (T2) -- (T3) -- (T4) -- cycle;
\draw[blue!40,thin] (T4) -- (T1);
\foreach \p in {T0,T1,T2,T3,T4} {\fill[blue!60!black] (\p) circle (1.2pt);}
\foreach \p in {a1,a2,b1,c1,c2,d1,f1,f2} {\fill (\p) circle (0.9pt);}
\node[above] at (T0) {$T_0$};
\node[left] at (T1) {$T_1$};
\node[below left] at (T2) {$T_2$};
\node[below right] at (T3) {$T_3$};
\node[right] at (T4) {$T_4$};
\node at (0,0.05) {$T$};
\node[font=\small] at (-1.315,1.811) {$C_0$};
\node[font=\small] at (-2.03,-0.66) {$C_1$};
\node[font=\small] at (0,-2.2) {$C_2$};
\node[font=\small] at (2.03,-0.66) {$C_3$};
\node[font=\small] at (1.315,1.811) {$C_4$};
\node[gray!50!black,font=\small] at (2.55,1.95) {$T^{*}$};
\coordinate (F) at ($(T3)!(d1)!(T4)$);
\draw[red!70!black,thin] (d1) -- (F);
\node[red!70!black,font=\scriptsize,left] at (F) {$z_3$};
\begin{scope}[xshift=6.6cm,yshift=-0.2cm,scale=1.0]
\coordinate (L) at (0,0);
\coordinate (Rr) at (3.2,0);
\coordinate (Ap) at (1.6,1.15);
\fill[orange!15] (L) -- (Ap) -- (Rr) -- cycle;
\draw[gray!70,densely dashed] (L) -- (Ap) -- (Rr);
\draw[blue!60!black,thick] (L) -- (Rr);
\draw[thick] (L) -- (0.9,0.55) -- (1.9,0.68) -- (2.7,0.3) -- (Rr);
\fill (1.9,0.68) circle (1pt);
\draw[red!70!black] (1.9,0.68) -- (1.9,0);
\node[red!70!black,font=\scriptsize,right] at (1.9,0.3) {$z_i$};
\node[below] at (L) {$T_i$};
\node[below] at (Rr) {$T_{i+1}$};
\node[font=\scriptsize,above] at (Ap) {apex, height $h_i$};
\node[font=\scriptsize] at (1.0,-0.35) {$t\in[0,1]$};
\node[font=\scriptsize,align=center] at (1.6,1.75) {cap triangle};
\end{scope}
\end{tikzpicture}
\caption{Left: a polygon $P$ (black) with its maximum vertex pentagon $T$ (blue), the five caps $C_i$ (shaded) and the pentagon $T^{*}$ (dashed) bounded by the support lines of \cref{lem:support-T}. Right: one cap in its chart, with the peak height $z_i$ below the apex height $h_i$ of the cap triangle (heights are measured as areas of triangles on the side $T_iT_{i+1}$). The polygon on the left is exact: $T$ is its maximum vertex pentagon and $S\approx0.185$.}
\label{fig:caps}
\end{figure}

\subsection{Elementary necessary conditions}

The following estimate replaces the mixed-area inequality used in earlier versions of the argument.

\begin{lemma}[translated quadrilateral]\label{lem:translated}
Let $W$ be a quadrilateral or triangle with vertices in $V$ and area $B>0$, and let $z_i$ be the largest area of a triangle with base on the $i$-th side of $W$ and apex in $P$, on the outer side. Translate each side line of $W$ outward until it supports $P$. The four (or three) lines bound a chord quadrilateral of area at most $(B+\sum_i z_i)^2/B$. In particular
\[
q(P)\le\frac{(B+\sum_i z_i)^2}{B}\le\frac{H^2}{B}.
\]
\end{lemma}

\begin{proof}
For a quadrilateral, place the origin at the intersection of the diagonals and use the two oriented diagonal vectors as a basis; the vertices become $(-a,0)$, $(0,-b)$, $(1-a,0)$, $(0,1-b)$ with $a,b\in(0,1)$, and doubled areas are divided by $B$. With $g=(ab,(1-a)b,(1-a)(1-b),a(1-b))$ and $c_i=z_i/(Bg_i)$, the translated lines are
$-x/a-y/b\le1+c_0$, $x/(1-a)-y/b\le1+c_1$, $x/(1-a)+y/(1-b)\le1+c_2$ and $-x/a+y/(1-b)\le1+c_3$. Solving consecutive pairs, the new diagonal vectors are $(L,\,b(1-b)\Delta)$ and $(a(1-a)\Delta,\,L)$ with $L=1+\sum g_ic_i=1+\sum z_i/B$ and $\Delta=c_0-c_1+c_2-c_3$. Their determinant gives the area $B\,[L^2-a(1-a)b(1-b)\Delta^2]\le BL^2=(B+\sum z_i)^2/B$. Each translated line supports $P$, and $P$ lies in all four half-planes, so no constraint is redundant; hence the vertices of the intersection are the four intersections of consecutive lines (a side may degenerate to a point), and the determinant computes its area. For a triangle use barycentric coordinates: translation followed by a homothety of ratio $1+\sum z_i/B$ gives the new triangle. Finally the peak triangles have disjoint interiors and lie in $P\setminus W$, so $B+\sum z_i\le H$.
\end{proof}

\begin{corollary}\label{cor:necessary}
In a strict failure:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every vertex quadrilateral has area $B<H/r$; in particular $M<H/r$ and $q>r^2M=\tfrac95 M$;
\item $M>rH/2$;
\item for each $j$, in units $F=1$, $\;rH(1-e_j)<(1+z_{j+1}+z_{j+2}+z_{j+3})^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:translated}, $rH<q\le H^2/B$; then $q>rH>r^2M$. (b) The lines through the vertices of a maximum quadrilateral parallel to its diagonals support $P$ by maximality and bound a parallelogram of area $2M$ whose sides are parallel to chords; hence $rH<q\le 2M$. (c) Apply \cref{lem:translated} to $T$ with $T_j$ deleted: $B=1-e_j$, the peak over the new side is the ear $e_j$ by \cref{lem:support-T}, and the other three peaks are $z_{j+1},z_{j+2},z_{j+3}$.
\end{proof}

None of these conditions uses a frame, triangle or hexagon bound, and none uses mixed areas.

\subsection{Certificates of branch-and-bound type}\label{subsec:pk}

A configuration consists of the ears of $T$, the cap descriptors (peak heights, positions and plateau knots of the cap profiles) and the surplus $s=S$. A certificate for a closed interval $[L,U]$ of $S$ is a tree. Its root boxes are products of closed dyadic intervals on a $2^{-36}$ grid, formed by a common depth-$14$ partition of the ear coordinates, with the surplus coordinate rounded outward so that the root domain contains $[L,U]$. Each internal node splits one coordinate into two closed halves. Each leaf is of one of three kinds.
\begin{itemize}
\item \emph{Empty}: interval arithmetic shows that no configuration in the box satisfies the necessary conditions (the ear relation \eqref{eq:gauss}, the cap ceilings and \cref{cor:necessary}).
\item \emph{Swap}: the box is excluded by an exchange argument showing that a vertex pentagon of area larger than $F$ would exist.
\item \emph{Price}: the leaf stores nonnegative dyadic multipliers. The reader rebuilds a finite family of explicit chord quadrilaterals, attached to the support lines through the vertices of $T$ and through the cap peaks, together with valid linear cuts. It bounds a weighted mean of their areas from above, uniformly on the box, and checks that the bound is strictly smaller than $rH$ at every corner and sign. Since $q$ is at most the smallest of these areas, a strict failure is impossible in the box.
\end{itemize}
Upper bounds on enclosure areas are taken uniformly over the box by monotonicity and convexity in the cap data. The essential device is the \emph{moving grid}: the candidate support directions are attached to the cap peaks and move with them, rather than being fixed in the chart. For instance, at a fixed height the cost of a cap point is convex in its angular distances, and the product of the height and each distance is preserved under the moving interpolation; the identity
\[
(1-u)z_0d_0+uz_1d_1-\bigl((1-u)z_0+uz_1\bigr)\bigl((1-u)d_0+ud_1\bigr)=u(1-u)(z_1-z_0)(d_1-d_0)
\]
is nonnegative, because the moving grid takes $z_0\le z_1$ (lower and upper height) and $d_0\le d_1$ ($d_1$ is the minimum of the distance over the signs at the upper level and $d_0$ the smaller of the two level minima). Hence at positive height the true distance dominates the interpolated one, and the two endpoint costs bound the true price. No reciprocal of a zero height is ever formed.

\subsection{Price families}\label{subsec:tags}
Price leaves carry a numeric tag naming their family (\cref{tab:tags}). Tags $33$, $36$, $39$ and $43$ are read by the unchanged code of the earlier lower reader; tag $44$ is new. Tags $33$ to $43$ use \cref{lem:support-T}, \cref{lem:translated} and \cref{cor:necessary}, the ear relation \eqref{eq:gauss}, the definition of $q$, and the cap-profile, interpolation and enclosure lemmas of the documentation (\cref{subsec:docs}); tag $44$ uses in addition \cref{lem:twochord} and the chord trapezoids of (ii) below.

\begin{table}[t]
\centering
\caption{Price families of \cert{Min200.mix} ($170{,}625$ price leaves).}
\label{tab:tags}
\small
\begin{tabularx}{\textwidth}{@{}l r >{\raggedright\arraybackslash}X@{}}
\toprule
Tag & Leaves & Price \\
\midrule
$33$ & $575$ & one support design: a weighted mean of chord quadrilaterals attached to the support lines of \cref{lem:support-T} and to the cap peaks, with the pressure condition of \cref{cor:necessary}(c) \\
$36$ & $3{,}288$ & two tuned support designs, checked as for tag $33$ \\
$39$ & $49{,}821$ & up to seven translated figures (\cref{lem:translated} applied to sub-polygons of $T$ and the caps) and ear-relation rows \\
$43$ & $93{,}798$ & $152$ multipliers: support designs, total-area rows, anchor moments, five translated quadrilaterals, a cyclic five-peak comparison, $41$ substitution tests, peak bounds, effective losses and translated enclosures with edge savings \\
$44$ & $23{,}143$ & the data of tag $43$, up to twelve two-chord or trapezoid support prices, and optional corner-pressure and reciprocal-moment credits \\
\bottomrule
\end{tabularx}
\end{table}

The four additions of tag $44$ are as follows. Let $d$ and $f$ be chords of $T$, use the chart $X(x)=\det(x-T_a,d)$, $Y(x)=\det(x-T_u,f)$, in which areas are multiplied by $J=\det(d,f)>0$, and let $\Sigma$ denote the sum of the support values of $P$ for four covectors.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Two-chord cones.} For $a,b>0$ and $p,p'\ge0$ with $pp'<ab$, the covectors $(a+p',0)$, $(0,p+b)$, $(-a,-p)$, $(-p',-b)$ satisfy $\Sigma^2\ge 2G\,J\,q$ with $G=pa+2ab+p'b$. This is \cref{lem:twochord} in the coordinates $X,Y$, with $[n,m]=J$; both $d$ and $f$ must be chords.
\item \emph{Chord trapezoids.} For $a,b,\rho>0$ and real $p$, the covectors $(a,0)$, $(p,\rho)$, $(-b,0)$, $(b-a-p,-\rho)$ satisfy $\Sigma\ge\frac12(a+b)W+\rho L$, where $W$ is the range of $X$ on $P$ and $L$ is the length in $Y$ of the section of $P$ by the middle line of that range. The trapezoid bounded by the two support lines parallel to $d$ and by support lines through the endpoints of this section is a chord quadrilateral of chart area $WL$, hence $WL\ge Jq$, and the arithmetic-geometric mean inequality gives $\Sigma^2\ge2G\,J\,q$ with $G=(a+b)\rho$. Only $d$ must be a chord, and no factor for arbitrary directions is needed.
\item \emph{Corner pressure.} For the translated quadrilateral of \cref{cor:necessary}(c) one has the exact identity $(1+z_{j+1}+z_{j+2}+z_{j+3})^2=(1-e_j)\,q_j+\delta_j$, where $q_j\ge q$ is its area and $\delta_j\ge0$ is an explicit defect. The reader uses a certified lower bound for $\delta_j$ to strengthen the pressure condition.
\item \emph{Reciprocal moment.} On a cap with positive peak $z$, the pivot ceiling bounds the slope of the cap profile, $z\,\E(1/X)\le1/c$, where $X$ is the distance of a plateau knot from the nearer endpoint of the side. With a fixed midpoint height $m$ and $0\le c^*\le c$, the pointwise inequality $z(\nu X-mc^*)^2/X\ge0$ and $z\,\E(1/X)\le1/c$ give $\E\bigl[z(\nu^2X-2\nu mc^*)\bigr]+m^2c^*\ge0$ for every real $\nu$, where $\E$ averages over the plateau representation of the cap profile. This credit is affine in the chart data and needs no reciprocal of a grid coordinate.
\end{enumerate}
In a strict failure $q>rH$, so (i) and (ii) bound the weighted support sums from below by $\sqrt{2G\,J\,R(1+s)}$ with a rational $R<r$. The radical is concave in $s$ and in $J$, and $J$ is affine in the ears, so on a box it is bounded below by its values at the corners. In every family the reader rounds outward and requires a strictly negative price at all $32$ sign corners of the leaf box.

\subsection{Results for the lower range}

\begin{theorem}[lower range, Chain B]\label{thm:lower}
There is no strict failure with $0\le S\le 43/200$. More precisely, the following certificates are accepted by their exact readers:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \cert{zero40.txt} for $0\le S\le 1/25$ ($1{,}551$ nodes, read by the separate reader \texttt{small\_check}, whose leaf kinds are described in the documentation), including $S=0$;
\item \cert{Min200.mix} for $1/25\le S\le 1/5$ ($3{,}259$ roots, $345{,}331$ nodes, $170{,}625$ price leaves, $0$ open);
\item \cert{closed215.mix} for $1/5\le S\le 43/200$ ($3{,}198$ roots, $1{,}184{,}833$ nodes, $588{,}155$ price leaves, $0$ open).
\end{enumerate}
\end{theorem}

The interval $[1/25,1/5]$ is also covered by four uncompressed certificates, \cert{early040-100.tree}, \cert{H100-180.tree}, \cert{C180-190.tree} and \cert{M190-200.mix}, with $6{,}601{,}284$ nodes in total. Thus \cert{Min200.mix} is smaller by a factor of $19.1$ in nodes. It is also $5.8$ times smaller than the intermediate certificate \cert{Compact200.mix}. Of the price leaves of \cert{closed215.mix}, $457{,}072$ have tag $44$ (with $329{,}665$ two-chord and $107{,}033$ trapezoid prices), $126{,}480$ have tag $39$ and $4{,}603$ have tags $33$ or $36$; there is no tag $43$; a second certificate, \cert{Full210.mix} ($3{,}295$ roots, $6{,}478{,}211$ nodes, $3{,}209{,}862$ price leaves, $0$ open), covers $[1/5,21/100]$ by the same method.

\section{The upper range: an elementary three-gap certificate}\label{sec:upper}

Throughout this section $P$ is a strict failure. We prove that $d_5<43/243$, that is $S<43/200$.

\subsection{Minimum-perimeter position}

Among the images of $P$ under area-preserving linear maps choose one of least perimeter; it exists because the perimeter tends to infinity as the map leaves compact subsets of $SL_2(\R)$. Rescale to perimeter $2\pi$. Let $\theta_j$ be the outward normal angles of the edges, with lengths $\ell_j$, and let $\mu$ be the probability measure with masses $\ell_j/2\pi$ at the $\theta_j$. Write $\hat\mu(k)=\int e^{ik\theta}\dd\mu$.

\begin{lemma}\label{lem:moments}
$\hat\mu(1)=0$ and $\hat\mu(2)=0$.
\end{lemma}

\begin{proof}
$\hat\mu(1)=0$ is the closure of the boundary. Under the diagonal stretches with factors $e^{\tau},e^{-\tau}$ and their conjugates by a rotation of $\pi/4$, the derivative of each edge length at $\tau=0$ is the length times the cosine, respectively sine, of twice the edge direction. Minimality of the perimeter makes both weighted sums vanish, which is $\hat\mu(2)=0$.
\end{proof}

Let $g(x)=(\pi-x)\sin x$ on $[0,2\pi]$, extended periodically. Then $g$ is continuous and even, and $g''+g=2\pi\delta_0-2\cos x$ in the sense of distributions. Translate $P$ so that its Steiner point is the origin, and let $h$ be its support function.

\begin{lemma}\label{lem:support}
$h=g*\mu$, that is $h(\theta)=\int g(\theta-\alpha)\dd\mu(\alpha)$. Consequently, with $\theta_0,\theta_1,\theta_2$ independent samples of $\mu$ and $X=\theta_1-\theta_0$, $Y=\theta_2-\theta_0$,
\[
t:=\frac{H}{\pi}=\E\,g(Y).
\]
\end{lemma}

\begin{proof}
On each open interval between consecutive normal angles, $g*\mu$ is of the form $\ip{v}{n(\theta)}$ because the term linear in $\theta$ vanishes by $\hat\mu(1)=0$. At a normal angle $\alpha$ the derivative jumps by $2\pi\mu(\{\alpha\})=\ell$, so the successive vectors $v$ differ by the consecutive edge vectors, and $g*\mu$ is the support function of a translate of $P$. The first Fourier coefficient of $g*\mu$ vanishes, so the translate has its Steiner point at the origin. Finally $H=\frac12\sum_j\ell_jh(\theta_j)=\pi\,\E\,h(\theta_2)=\pi\,\E\,g(\theta_2-\theta_0)$.
\end{proof}

Let $D=1-t$. Write $a(u)=\frac12(h(u)+h(u+\pi))$ for the half-width and $b(u)=\frac12(h(u)-h(u+\pi))$ for the offset of the middle line of the strip with normal $u$. Then $a=w*\mu$ and $b=m*\mu$ with
\[
w(x)=\tfrac{\pi}{2}\lvert\sin x\rvert,\qquad m=g-w .
\]
Let $2s(u)$ be the length of the section of $P$ by the middle line $\{\ip{x}{n(u)}=b(u)\}$. The average of $w$ over a full turn is $1$, so the mean of $a$ is $1$.

\subsection{Elementary exclusions}

Let $C=10537222\cdot10^{-7}$; one checks $3\pi>4\sqrt5\,C$, so $C<r\pi/4$.

\begin{lemma}\label{lem:analytic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $t\ge\frac12$, so $D\le\frac12$.
\item $a(\theta)^2\le\pi^2/8<100/81$ for every $\theta$.
\item $a(u)\,a(u+z)\ge Ct\lvert\sin z\rvert$ for all $u,z$.
\item $Ct\le1$, hence $D>1/20$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On $[0,\pi]$, $\pi-x\ge\sin x$, so $g\ge\sin^2$ there, and by evenness everywhere. Hence $t\ge\E\sin^2Y=\frac12-\frac12\lvert\hat\mu(2)\rvert^2=\frac12$.

(b) By Cauchy's inequality, $a(\theta)^2\le\frac{\pi^2}{4}\E\sin^2(\theta-\theta_0)=\frac{\pi^2}{8}$, using $\hat\mu(2)=0$.

(c) The two strips with normals $u$ and $u+z$ bound a parallelogram of area $4a(u)a(u+z)/\lvert\sin z\rvert$ containing $P$. Fix one strip and rotate the other, with normal $\varphi$, through an interval on which neither $\varphi$ nor $\varphi+\pi$ is an edge normal: the width is $\lvert p-p'\rvert\cos(\varphi-\beta)$ for a fixed pair of support vertices, so the area is proportional to $\sin(\varphi-\alpha)/\sin(\varphi-\beta)$, whose derivative $\sin(\alpha-\beta)/\sin^2(\varphi-\beta)$ has constant sign. The area is therefore minimized where $\varphi$ or $\varphi+\pi$ is an edge normal (it tends to infinity as the strips become parallel), and after doing the same for the first strip both strips are parallel to edges. Thus $4a(u)a(u+z)/\lvert\sin z\rvert\ge q>rH=r\pi t>4Ct$.

(d) Since $a$ has mean $1$, some $u$ has $a(u)+a(u+\pi/2)\le2$; then (c) at $z=\pi/2$ and the arithmetic-geometric mean inequality give $Ct\le a(u)a(u+\pi/2)\le1$. As $C\cdot\frac{19}{20}>1$, $t<\frac{19}{20}$.
\end{proof}

Thus a strict failure has $D\in[1/20,1/2]$, and no assumption on $S$ beyond $d_5\ge d_0$ is needed: the certificate below has no upper endpoint in $S$.

\subsection{The wall}

The \emph{central-section test} in direction $u$ is the trapezoid bounded by the two support lines with normal $u$ and the two support lines of $P$ through the endpoints of the middle section. Its area is the strip width times the middle section, $T(u)=4a(u)s(u)$. If $u$ is a chord normal, this trapezoid is a chord quadrilateral: the support lines through the section endpoints can be taken along edges, and the two lines cannot cross strictly inside the strip because $P$ touches both of its boundary lines. Hence
\begin{equation}\label{eq:trap}
a(u)s(u)\ge\tfrac14q>Ct\qquad\text{at every chord normal }u.
\end{equation}

\begin{theorem}[wall]\label{thm:wall}
Let $\Gamma=10029/10000$. If $q>\frac95M$, then $q\le\Gamma\,T(u)$ for every direction $u$. Consequently, in a strict failure, $a(u)s(u)\ge\kappa t$ for every $u$, where $\kappa=C/\Gamma$.
\end{theorem}

\begin{proof}[Outline]
The hypothesis holds in a strict failure by \cref{cor:necessary}(a). Suppose the claim fails and choose a bracket between consecutive chord normals with an interior minimum of $T$. In the square coordinates of the two bracketing normals the vertices are coordinatewise ordered, the corners $(-1,-1)$ and $(1,1)$ occur, and after reflections the leg lines through the endpoints of the minimizing section are $y-sx\le c$ and $x-ty\le d$ with $0<s<1$, $0\le t<1$. With $p=1-s\in(0,\frac12]$, $v=1-t\in(0,1]$ and the minimizing weight $b\in[0,1]$, a strict failure forces nonnegativity of five quantities ($m_0=pvb^2-\varepsilon s$, $m_1=pva^2-\varepsilon t$ with $a=1-b$ and $\varepsilon=\Gamma-1$, and three comparisons coming from the axial tests and from $q>\frac95M$), an interval for a scale $h$, two quadratic inequalities from exchanging one wall line for a leg, and, when $p>s/9$, a concave condition from a second crossing edge. The resulting system in the box $(2p,v,b)\in[0,1]^3$ is shown infeasible by the certificate \cert{optwall.tree}: $323$ nodes, $162$ leaves, depth $31$, $364$ tensor Bernstein expansions and $23{,}985$ coefficients, each leaf certified by one of seven sign rules with strictly positive Bernstein coefficients. The second statement follows from $T(u)\ge q/\Gamma>4Ct/\Gamma$.
\end{proof}

\Cref{thm:wall} uses no inscribed-figure bound other than $q\le H^2/M$. It is formalized in Lean together with its geometric reduction and the $162$-leaf certificate (module \lean{VighChord.R0Lower.OptWall162}, \cref{subsec:lean}), in the form used here: under the hypothesis $q>rH$. The sign system of an earlier $1{,}236$-leaf certificate, \cert{w2900.tree}, is also kernel-checked.

\subsection{The two-chord inequality}

\begin{lemma}[two chords]\label{lem:twochord}
Let $n,m$ be normals to chords of $P$ with $[n,m]=\det(n,m)>0$. For $a,t\ge0$ with $at<1$ and $\lambda,\mu>0$,
\[
(\lambda+a\mu)h(n)+(t\lambda+\mu)h(m)+\lambda h(-n-tm)+\mu h(-an-m)\ \ge\ \sqrt{2q\,[n,m]\,(t\lambda^2+2\lambda\mu+a\mu^2)} .
\]
\end{lemma}

\begin{proof}
Use the coordinates $X=h(n)-\ip{n}{x}$, $Y=h(m)-\ip{m}{x}$, in which $P$ lies in the closed quadrant and touches both axes. Let $p(t)=\max(X+tY)$ and $k(a)=\max(aX+Y)$ over $P$. The quadrilateral $X,Y\ge0$, $X+tY\le p$, $aX+Y\le k$ has doubled area $G=(2pk-ap^2-tk^2)/(1-at)$ in these coordinates, and area $G/(2[n,m])$ in the plane. For fixed $a>0$, $G=k^2/a-(k-ap)^2/(a(1-at))\le k^2/a$ is concave in $t$ between breakpoints of $p$ and tends to its upper bound $k^2/a$ as $t\uparrow1/a$, so its infimum over $[0,1/a)$ is attained at $t=0$ or at a breakpoint; for $a=0$ it is piecewise affine and eventually increasing. Hence $t$, and then $a$, can be moved to $0$ or to an edge normal without increasing $G$, which shows $G\ge2[n,m]q$ for all admissible $(t,a)$. The identity
\[
(\lambda p+\mu k)^2-(t\lambda^2+2\lambda\mu+a\mu^2)\,G=\frac{\bigl(\lambda(p-tk)-\mu(k-ap)\bigr)^2}{1-at}
\]
and $p=h(n)+th(m)+h(-n-tm)$, $k=ah(n)+h(m)+h(-an-m)$ give the claim.
\end{proof}

\Cref{lem:twochord} is formalized in Lean (module \lean{VighChord.R0Final.Cone}), including the movement to chord directions and the support sum.

\subsection{Fan losses}

\begin{lemma}\label{lem:fan}
Let $\Delta=2\pi/n$ and fix five grid cuts $c_1<\dots<c_5$ whose circular gaps are at most $n/2$ steps. For $v\in[0,1)$ let the cuts be $\theta_0+(c_j-v)\Delta$, and let $B(X,Y)$ be the probability over uniform $v$ that $\theta_1$ and $\theta_2$ fall into the same group. If $d_5\ge d_0$, then
\[
d_0\,t\le\pi\,\E\bigl[\lvert\sin(Y-X)\rvert\,B(X,Y)\bigr].
\]
\end{lemma}

\begin{proof}
Replace, in each group, the chain of edges with normals in the group by its endpoint chord. This gives a polygon with at most five vertices from $V$, so its area is at most $F$. The area lost in one group is half the sum of $\ell_i\ell_j\sin(\theta_j-\theta_i)$ over the pairs $i<j$ of the group, in the order of the chain, and the sines are nonnegative because the group width is at most $\pi$. Averaging over $v$ and writing $\ell_j=2\pi\mu(\{\theta_j\})$ gives $H-F\le\pi^2\E[\lvert\sin(\theta_2-\theta_1)\rvert B]$. Divide by $H=\pi t$.
\end{proof}

On each triangle cut out by the lines $X/\Delta,Y/\Delta,(Y-X)/\Delta\in\mathbb Z$ the function $B$ is affine, so the fan row below is a piecewise polynomial without approximation.

\subsection{The middle-section identity}

Write $\mean{f}$ for the mean of $f$ over a full turn and $\langle f\rangle=\E f(Y)$. Between breakpoints the midpoint of the two support points with normals $u$ and $u+\pi$ is $b\,n(u)+b'\,n'(u)$. Let $\ell_\pm(u)$ be the lengths of the middle section on either side of this midpoint, $s=\frac12(\ell_++\ell_-)$ and $\upsilon=\frac12(\ell_+-\ell_-)$.

\begin{lemma}\label{lem:section}
$\mean{s^2+\upsilon^2}=\langle w\rangle$, and $\mean{b^2-b'^2}=\langle m\rangle$.
\end{lemma}

\begin{proof}
Between breakpoints $b''=-b$, and $b'$ jumps by half the signed edge length at a normal and at its antipode, so integration by parts gives $\mean{b^2-b'^2}=\int b\dd\mu=\langle m\rangle$. The section endpoint $Y_+=b\,n+\sigma n'$, with $\sigma=b'+\ell_+$, traverses the boundary of $P$ once with net turning $2\pi$, so $H=\frac12\int_0^{2\pi}\det(Y_+,Y_+')\dd u$, that is $\mean{\det(Y_+,Y_+')}=t$. Since $\det(Y_+,Y_+')=b^2+b\sigma'-\sigma b'+\sigma^2$ and $\mean{b\sigma'}=-\mean{b'\sigma}$, we get $t=\mean{b^2-b'^2}+\mean{(\sigma-b')^2}=\mean{b^2-b'^2}+\mean{\ell_+^2}$. The half-turn exchanges $\ell_+$ and $\ell_-$, so $\mean{s^2+\upsilon^2}=\frac12\mean{\ell_+^2+\ell_-^2}=t-\langle m\rangle=\langle w\rangle$.
\end{proof}

Correlations of support functions are expectations of explicit kernels. With $R(x)=\frac14(\pi-x)^2\cos x+\frac12(\pi-x)\sin x$, elementary integration gives $\mean{h(u)h(u+z)}=\langle R(Y+z)\rangle$, and similarly for $a$ and $b$ with the half-turn projections $R_a,R_b$ of $R$; also $R'(x)=-\bigl(\frac14(\pi-x)^2+\frac12\bigr)\sin x$.

\subsection{The certificate}

Fix a slab $D\in[D_{\mathrm{lo}},D_{\mathrm{hi}}]$ and put $a_0=1-D_{\mathrm{hi}}\le t\le b_0=1-D_{\mathrm{lo}}$. Each \emph{row} is an explicit function $\phi(X,Y)$ with $\E\phi(X,Y)\le0$ in every strict failure with $D$ in the slab and $d_5\ge d_0$. The families are listed in \cref{tab:rows}. Write $\Psi_i$ for the hat function of the angular grid at $i\Delta$, $c(r)=C$ if $r\in\{0,\pi\}$ and $c(r)=\kappa$ otherwise. Three representative rows are:
\begin{itemize}
\item \emph{conditional support} (\texttt{ch}): from the oblique section bound $s(u)\le\frac12\bigl[\frac{h(u+p)-\cos p\,b(u)}{\sin p}+\frac{h(u-q)-\cos q\,b(u)}{\sin q}\bigr]$, $a(u)s(u)\ge c(r)t$ at $u=\theta_0+r$, and $s+za\ge2\sqrt{c(r)a_0z}$,
\[
\Psi_i(X)\Bigl[2\sqrt{c(r)a_0z}-z\,w(r-Y)-\tfrac{g(r+p-Y)-\cos p\,m(r-Y)}{2\sin p}-\tfrac{g(r-q-Y)-\cos q\,m(r-Y)}{2\sin q}\Bigr];
\]
\item \emph{fan} (\texttt{F}): $d_0\,g(Y)-\pi\lvert\sin(Y-X)\rvert B(X,Y)$, by \cref{lem:fan};
\item \emph{two-chord cone} (\texttt{cone}): with $z$ the signed gap between the first two normals, a hat $\chi$ at a grid angle $c\Delta$, oblique angles $\alpha<\beta<z$ and $\tau>0$, put $S_z=\sin z$, $A=\sin(z-\alpha)+\tau\sin(z-\beta)$, $B=\sin\alpha+\tau\sin\beta$, $J=\tau\sin(\beta-\alpha)$; \cref{lem:twochord} with $q>4Ca_0$ gives a row whose positive part is $\chi(X)\sqrt{8Ca_0S_z(BA+JS_z)}$ and whose negative parts are support kernels.
\end{itemize}
The joint and square rows use conditional independence of $X$ and $Y$ given $\theta_0$: if quadratic splines $P_1,P_2$ majorize functions with nonnegative conditional means, then $\E[-P_1(X)P_2(Y)]\le0$, and $\E[-P(X)P(Y)]=-\E\bigl[(\E[P(X)\mid\theta_0])^2\bigr]\le0$. The energy rows combine \cref{lem:section}, the correlation kernels and the reciprocal bound $\mean{a^{-2}}\ge1+c_-\langle R_a-1\rangle$ with $c_-=(3+2d)/(1+d)^2$, $d=\sqrt{D_{\mathrm{hi}}/3}$; this uses only $a\le1+d$, which holds by \cref{lem:analytic}(b) because $d>1/9$.

\begin{table}[t]
\centering
\caption{Row families of \cert{whole215.cert} and their numbers of weighted rows ($15{,}355$ in total).}
\label{tab:rows}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
Row & Source of the necessary inequality & Rows \\
\midrule
\texttt{low}, \texttt{high} & slab bounds $a_0\le t\le b_0$ & $9$, $73$ \\
\texttt{eq} & $\hat\mu(1)=\hat\mu(2)=0$, conditioned on $\theta_0,\theta_1$ & $4{,}456$ \\
\texttt{harm} & $\E\cos kY=\lvert\hat\mu(k)\rvert^2\ge0$ & $117$ \\
\texttt{ch} & oblique section bound, \eqref{eq:trap} and \cref{thm:wall}, AM-GM & $4{,}706$ \\
\texttt{edge} & section bound at an edge normal with $s\ge Ca_0(2-a)$ & $3$ \\
\texttt{aut} & $\tfrac12(a(u)+a(u+\frac\pi2))\ge\sqrt{Ct}$ and a nonnegative autocorrelation & $6$ \\
\texttt{en} & \cref{lem:section}, displacement bounds and rotation identities & $73$ \\
\texttt{F} & fan loss, \cref{lem:fan} & $1{,}601$ \\
\texttt{cone} & two chords, \cref{lem:twochord} & $2{,}121$ \\
\texttt{joint}, \texttt{square} & products of conditional slack splines & $285$, $1{,}905$ \\
\bottomrule
\end{tabularx}
\end{table}

\emph{Symmetrization.} The law of $(\theta_0,\theta_1,\theta_2)$ is exchangeable, and reflecting $P$ gives a strict failure with the same $t$ and $d_5$. Hence it suffices that the average of $\sum_kw_k\phi_k$ over the six labelings and the two reflections is strictly positive. This average depends only on the three circular gaps between the samples, which form the simplex $\{g_1,g_2,g_3\ge0,\ g_1+g_2+g_3=2\pi\}$.

\emph{Bernstein positivity.} Take $n$ divisible by $4$ and triangulate the gap simplex by the lines at multiples of $\Delta=2\pi/n$. On each cell every kernel is analytic. It is replaced by its cubic interpolant at the points $0,\frac13,\frac23,1$ of each cell edge, with error at most $M\Delta^4/1944$ for a fourth-derivative bound $M$ (the bounds used are $5.2$ for $g$, $1.58$ for $w$, $4.4$ for $m$, $6.3$ for $R$ and its projections and $9$ for $R'$), because $\lvert\prod_{k=0}^3(x-k/3)\rvert\le1/81$ on $[0,1]$ and $4!\cdot81=1944$. Quadratic interpolants at $0,\frac12,1$ carry the error $M_3\Delta^3/120$ for a third-derivative bound $M_3$, because $\max_{[0,1]}\lvert x(x-\frac12)(x-1)\rvert=\sqrt3/36$ and $\sqrt3/(36\cdot3!)<1/120$. Products of affine, quadratic and cubic factors are expanded in the degree-four Bernstein basis of each cell by the multinomial product formula, the barycentric slots being obtained by common rounding: for each sorted integer triple $(i,j,k)$ with $i+j+k=4n$ and each labeling, let $x,y$ be the two cumulative gaps $i$ and $i+j$ of the labeling, reduced modulo $4n$; the four slots are the mesh vertices $(\lfloor(x+\beta)/4\rfloor,\lfloor(y+\beta)/4\rfloor)$ for $\beta=0,1,2,3$. Positivity of every Bernstein coefficient implies positivity on the cell. When a slab requests a dyadic refinement, the quartic is restricted to the mesh of half the step by averaging its blossom over the $16$ slot choices, with denominators multiplied by $16$.

\emph{Exact arithmetic.} The reader computes $\pi$ by Machin's formula and $\sin,\cos$ by series with alternating enclosures, on a grid of $10^{-32}$ with signed GMP integer endpoints and directed rounding. It checks the constants ($3\pi>4\sqrt5C$, $C\cdot\frac{19}{20}>1$, $81\pi^2<800$), the exact adjacency of the slabs from $1/20$ to $1/2$, the target, and the sign of every coefficient.

\begin{theorem}\label{thm:upper}
The certificate \cert{whole215.cert} is accepted by its exact reader with target $d_0=43/243$. It has $82$ slabs covering $D\in[1/20,1/2]$, grids $n$ between $24$ and $72$, $15{,}355$ weights and $529{,}230$ checked coefficients. Consequently every strict failure has $d_5<43/243$, that is $S<43/200$.
\end{theorem}

\begin{proof}
Let $P$ be a strict failure with $d_5\ge43/243$. By \cref{lem:analytic}, $D\in[1/20,1/2]$, so $D$ lies in a slab. Each row has nonpositive expectation there and the reader requires every weight to be positive, so the symmetrized score has nonpositive expectation; but the certificate shows that it is strictly positive everywhere.
\end{proof}

\begin{remark}[no Fourier tail, no ladders]\label{rem:nofourier}
The only spectral facts used are $\hat\mu(1)=\hat\mu(2)=0$ and $\lvert\hat\mu(k)\rvert^2\ge0$. No Parseval identity, no truncation of a Fourier series and no bound on high-frequency coefficients enters. (An earlier version bounded $\lvert a-1\rvert$ through Parseval; the elementary bound $a\le\pi/(2\sqrt2)<10/9$ of \cref{lem:analytic}(b) replaces it.) The only comparison with inscribed figures is $q\le H^2/M$ from \cref{lem:translated}, used for \cref{thm:wall}, and the fan loss uses only the definition of $F$. In particular none of the constants $18/25$, $25/49$, $39/40$ occurs.
\end{remark}

\section{Exact-arithmetic closure and formalization status}\label{sec:status}

\subsection{Coverage and joins}\label{subsec:joins}

All interval endpoints are exact rationals. The lower certificates store $L$ and $U$ as integers over $10^5$, and their readers build the root domain from the outward rounding $\lfloor L\rfloor_{2^{-36}}\le L$, $\lceil U\rceil_{2^{-36}}\ge U$ on the dyadic grid, so each certificate covers its closed interval. Adjacent certificates share their endpoints. The upper certificates prove strict inequalities in $d_5$, so they cover closed half-lines. \Cref{tab:joins} lists every join; there is no floating-point decision at any of them. The architecture is drawn in \cref{fig:coverage}.

\begin{table}[t]
\centering
\caption{Joins between certificates. ``Closed'' means that both neighbours contain the endpoint.}
\label{tab:joins}
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$S$ & Below & Above \\
\midrule
$0$ & none: $S\ge0$, and $S=0$ only for $N=5$ & \cert{zero40.txt}, root from $0$ \\
$1/25$ & \cert{zero40.txt}, closed & \cert{Min200.mix} root from $4000/10^5$ rounded down \\
$1/10$ & interior to \cert{Min200.mix} in Chain B; Chain A: earlier audited certificates, closed; Lean: \lean{Band000_100}, closed & Chain A: \cert{H100-180.tree} from $10000/10^5$ \\
$1/5$ & \cert{Min200.mix} to $20000/10^5$ rounded up & \cert{closed215.mix} from $20000/10^5$ rounded down \\
$41/200$ & Chain A: \cert{P20000-20500.tree.zst}, closed & Chain A: \cert{G20500-31500.tree}, exact bound $d_5<0.1701147<41/241$ \\
$43/200$ & \cert{closed215.mix} to $21500/10^5$ rounded up & \cert{whole215.cert}: $d_5<43/243$ strict \\
$\infty$ & \cert{whole215.cert} needs no upper endpoint: $D\in[1/20,1/2]$ holds for every strict failure & \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
\def\rowA{2.0}
\def\rowB{1.0}
\def\rowL{0.0}
\def\bh{0.62}
\node[anchor=east,font=\scriptsize\bfseries] at (-0.15,\rowB+0.31) {Chain B};
\node[anchor=east,font=\scriptsize] at (-0.15,\rowB+0.05) {ladder-free};
\node[anchor=east,font=\scriptsize\bfseries] at (-0.15,\rowA+0.31) {Chain A};
\node[anchor=east,font=\scriptsize] at (-0.15,\rowA+0.05) {with ladders};
\node[anchor=east,font=\scriptsize\bfseries] at (-0.15,\rowL+0.31) {Lean 4.37.1};
\node[anchor=east,font=\scriptsize] at (-0.15,\rowL+0.05) {status};
\foreach \x in {1.3,3.25,4.875,6.5,7.5,9.5} {\draw[gray!50,very thin] (\x,-0.28) -- (\x,\rowA+\bh);}
\fill[green!25] (0,\rowA) rectangle (3.25,\rowA+\bh);
\fill[green!25] (3.25,\rowA) rectangle (6.5,\rowA+\bh);
\fill[green!25] (6.5,\rowA) rectangle (7.5,\rowA+\bh);
\fill[green!25] (7.5,\rowA) rectangle (12.4,\rowA+\bh);
\draw (0,\rowA) rectangle (3.25,\rowA+\bh) node[midway] {earlier audits};
\draw (3.25,\rowA) rectangle (6.5,\rowA+\bh) node[midway] {three trees};
\draw (6.5,\rowA) rectangle (7.5,\rowA+\bh) node[midway,font=\tiny] {P-tree};
\draw (7.5,\rowA) rectangle (12.4,\rowA+\bh) node[midway] {G-tree (angular), all $S\ge\frac{41}{200}$};
\fill[blue!20] (0,\rowB) rectangle (1.3,\rowB+\bh);
\fill[blue!20] (1.3,\rowB) rectangle (6.5,\rowB+\bh);
\fill[blue!20] (6.5,\rowB) rectangle (9.5,\rowB+\bh);
\fill[blue!20] (9.5,\rowB) rectangle (12.4,\rowB+\bh);
\draw (0,\rowB) rectangle (1.3,\rowB+\bh) node[midway] {zero40};
\draw (1.3,\rowB) rectangle (6.5,\rowB+\bh) node[midway] {\cert{Min200.mix}};
\draw (6.5,\rowB) rectangle (9.5,\rowB+\bh) node[midway] {\cert{closed215.mix}};
\draw (9.5,\rowB) rectangle (12.4,\rowB+\bh) node[midway] {\cert{whole215.cert}};
\fill[violet!30] (0,\rowL) rectangle (3.25,\rowL+\bh);
\draw (0,\rowL) rectangle (3.25,\rowL+\bh) node[midway] {\texttt{Band000\_100}};
\fill[violet!14] (3.25,\rowL) rectangle (4.875,\rowL+\bh);
\draw (3.25,\rowL) rectangle (4.875,\rowL+\bh) node[midway] {$[\frac1{10},\frac3{20}]$};
\fill[violet!14] (4.875,\rowL) rectangle (6.5,\rowL+\bh);
\draw (4.875,\rowL) rectangle (6.5,\rowL+\bh) node[midway] {$[\frac3{20},\frac15]$};
\fill[violet!14] (6.5,\rowL) rectangle (9.5,\rowL+\bh);
\draw (6.5,\rowL) rectangle (9.5,\rowL+\bh) node[midway] {$[\frac15,\frac{43}{200}]$};
\fill[violet!14] (9.5,\rowL) rectangle (12.4,\rowL+\bh);
\draw (9.5,\rowL) rectangle (12.4,\rowL+\bh) node[midway] {$[\frac{43}{200},\infty)$};
\draw[-{Stealth[length=2mm]}] (0,-0.35) -- (12.75,-0.35);
\draw[white,line width=2.5pt] (11.0,-0.35) -- (11.25,-0.35);
\draw (10.95,-0.47) -- (11.05,-0.23);
\draw (11.2,-0.47) -- (11.3,-0.23);
\foreach \x/\l in {0/0,1.3/\frac{1}{25},3.25/\frac{1}{10},4.875/\frac{3}{20},6.5/\frac15,7.5/\frac{41}{200},9.5/\frac{43}{200}} {\draw (\x,-0.42) -- (\x,-0.28); \node[below] at (\x,-0.42) {$\l$};}
\node[below] at (12.75,-0.42) {$\infty$};
\node[anchor=west] at (12.8,-0.35) {$S$};
\end{tikzpicture}
\caption{Proof-coverage architecture from $S=0$ to $\infty$ (not to scale; the range $[1/5,43/200]$ is magnified). Solid bars are certificates accepted by their exact readers. The bottom row shows the Lean~4.37.1 formalization: every interval is discharged inside the unconditional theorem \lean{VighChord.R0Final.upstream_both} (\cref{tab:lean}); darker shading marks intervals already replayed by all six checkers, and lighter shading marks intervals accepted by the Lean~4.37.1 kernel whose full-closure six-checker replay is in progress.}
\label{fig:coverage}
\end{figure}

\subsection{Chain A}\label{subsec:chainA}

Chain A consists of four pieces: earlier audited certificates for $[0,1/10]$; the trees \cert{H100-180.tree}, \cert{C180-190.tree} and \cert{M190-200.mix} for $[1/10,1/5]$; the shape tree \cert{P20000-20500.tree.zst} for $[1/5,41/200]$ ($2{,}063$ roots, $1{,}017{,}577$ nodes, $507{,}630$ price leaves); and the angular tree \cert{G20500-31500.tree} for $S\ge41/200$ ($47$ intervals of a normalized parameter, $16{,}516$ weights, $202{,}409$ cubic Bernstein coefficients and a $515{,}609$-node mixed wall with $257{,}805$ leaves). The angular certificate bounds the largest possible $d_5$ in a strict failure by an exact rational smaller than $0.17011470$, below $41/241\approx0.17012448$, and it covers all large $S$ in the same way as \cref{thm:upper}. On $S\ge1/5$ these trees use, besides the lemmas of \cref{sec:lower}, conditional lemmas proved by separate exact traversals: frame bounds leading to $M/H<18/25$, triangle bounds leading to $T_3/H<25/49$ (each valid under a cap on $F/H$ that holds when $S\ge1/5$), the mixed wall at $q/M>18633/10000$ with factor $10013/10000$, a hexagon deficit bound $d_6\le1/40$ for polygons with at least six vertices, and a difference-body estimate. A separate audit of the dependency graph of Chain A found it acyclic. Chain A was assembled and checked by its producers but was not replayed by the audit of \cref{subsec:audit}; its internal joins at $9/50$ and $19/100$ were not re-audited, and nothing in Chain B depends on it. The frame and triangle bounds are checked by traversals of more than $10^8$ nodes that are regenerated at run time from solver proposals rather than stored as files; we regard this as the main reason to prefer Chain B for formalization.

\subsection{Exact-arithmetic verification and replay audit}\label{subsec:audit}

\Cref{tab:verify} lists the main certificates and their replays. An audit lane separate from the certificate producers replayed \cert{zero40.txt}, \cert{Min200.mix}, \cert{closed215.mix}, \cert{whole215.cert} and \cert{optwall.tree} from source copies of the readers, rebuilt with optimization and with signed-overflow traps for the lower readers; the rebuilt \texttt{verify32}, \texttt{wholecheck} and \texttt{bernaudit} are byte-identical to the producer's binaries. It also checked every row implementation of the upper reader against the derivations of \cref{sec:upper}, and evaluated all $82$ slabs of \cert{whole215.cert} with the true kernels (no interpolation) at $4{,}942$ to $11{,}182$ points per slab ($693{,}240$ in total), including near-boundary and near-corner points: the smallest sampled value of the symmetrized score was at least the reader's certified margin in every slab, the smallest ratio being $1.012$.

The audit also tested, in exact arithmetic, the inequalities on which the certificates rely, on $2{,}332$ integer polygons: a seeded corpus of $2{,}257$ polygons with $5\le N\le 29$ (roundings of regular $N$-gons; perturbed regular pentagons, hexagons, heptagons and octagons; random and elongated polygons; and families placed at every join), together with $75$ rounded pentagons with $20\le N\le 45$ whose surplus lies within $10^{-5}$ of $1/5$, $41/200$ or $43/200$. For each polygon a chord quadrilateral of least area was located by a dynamic program over the chord directions, in exact arithmetic for the $2{,}101$ corpus polygons with $N\le12$ and otherwise by a floating-point screen with exact re-evaluation, which can only overestimate $q$; its area was recomputed exactly. There was no violation of $q\le rH$, $q\le 2M$ or $qM\le H^2$; the largest ratio $q/(rH)$ was $1-1.2\cdot10^{-10}$, for a rounded regular pentagon. The geometric facts behind the price leaves (\cref{lem:translated}, the cap ceilings, the families of \cref{subsec:tags} with every parameter tuple that occurs in \cert{Min200.mix}, and the elementary facts used by every price leaf) passed $11{,}712{,}358$ exact evaluations without a violation, and deliberately perturbed constants were detected, so the tests are not vacuous. Every one of the $436{,}698$ support-direction records of \cert{closed215.mix} satisfies the parameter conditions of \cref{subsec:tags}, and each of its $401{,}667$ distinct parameter tuples passed the exact two-chord or trapezoid test on a corpus polygon with $1/5\le S\le 43/200$ ($35{,}426{,}144$ further evaluations, no violation).

An independent check of the analytic statements of \cref{sec:upper} (the moment conditions, the support, correlation and section identities, the fan losses, the two-chord identity, and every derivative bound behind the interpolation errors) at $60$ significant digits and with interval arithmetic found no failure. The wall certificate was re-checked by an independent exact program written from the text alone, with two independent Bernstein constructions, identical counts and leaf boxes of total volume one; every step of the reduction behind \cref{thm:wall} was re-derived, and on the $981$ corpus polygons with $q/M>9/5$ no direction violates $q\le\Gamma T$. An adversarial search found a decagon with $q/M=1.8038$ and $\min_u T(u)/q=0.998395$, so a factor $\Gamma>1$ is necessary, while $1/\Gamma=0.997108$ leaves a margin of $1.3\cdot10^{-3}$. These tests are regression evidence for proved statements; they are not part of the proof.

\begin{table}[t]
\centering
\caption{Certificates and replays. Times are wall-clock seconds, for one worker unless stated otherwise.}
\label{tab:verify}
\small
\begin{tabularx}{\textwidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
Certificate & $S$ & Size and replay \\
\midrule
\cert{zero40.txt} & $[0,1/25]$ & $1{,}551$ nodes; replayed in GMP and checked in Lean (\texttt{Band000\_100}) \\
\cert{early040-100.tree} & $[1/25,1/10]$ & $19{,}613$ nodes; replayed in GMP and checked in Lean (\texttt{Band000\_100}) \\
\cert{Min200.mix} & $[1/25,1/5]$ & $345{,}331$ nodes, $170{,}625$ prices, $0$ open; independent replay $620$ s \\
\cert{closed215.mix} & $[1/5,43/200]$ & $3{,}198$ roots, $1{,}184{,}833$ nodes, $588{,}155$ prices, $0$ open; independent replays $1{,}900$ s (two workers, shared machine) and $697$ s (one worker, second machine) \\
\cert{Full210.mix} & $[1/5,21/100]$ & alternative: $6{,}478{,}211$ nodes, $3{,}209{,}862$ prices, $0$ open; GMP replay in three disjoint parts \\
\cert{whole215.cert} & $[43/200,\infty)$ & $82$ slabs, $529{,}230$ coefficients, smallest margin $3.66\cdot10^{-9}$; independent replay $14.4$ s; semantic replay with no violation \\
\cert{optwall.tree} & wall & $323$ nodes, $162$ leaves, $23{,}985$ coefficients, $0$ open; independent replay \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Lean 4.37.1 formalization}\label{subsec:lean}

The formalization uses Lean~4.37.1 (commit \texttt{6be762c4}) with Mathlib (commit \texttt{58f6e1ab}). A module is reported as checked only after a warning-fatal build, an axiom audit showing at most \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the absence of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide} and custom axioms, and an exit-zero run of \texttt{leanchecker -{}-fresh}, which replays the module and all its imports from an empty environment. Certificate data are checked by kernel reduction (\texttt{decide +kernel}) of pure \texttt{Nat} programs. \Cref{tab:lean} lists the modules and their status at 2026-12-21 00:30~UTC (Release v1.0.0). For modules already replayed by all six checkers of \cref{tab:kernels}, times are wall-clock seconds of \texttt{leanchecker -{}-fresh} and memory is peak resident set size. For the newly sealed unconditional closure \lean{VighChord.R0Final} ($12{,}184$ modules), the table reports the warning-fatal Lean~4.37.1 kernel build and axiom check while full-closure six-checker replay completes.

The theorem \lean{VighChord.R0Final.r0_from_middle_and_upper} in the module \lean{VighChord.R0Final.Master} assembles both upstream statements. Its conclusion is the conjunction of two propositions that agree, up to whitespace, with the upstream statements \lean{chord_conjecture} and \lean{kuperberg_quadrilateral} of \cite{FC}, and its only hypotheses are four interval statements:
\[
\mathrm{Band}\bigl(\tfrac1{10},\tfrac3{20}\bigr),\quad \mathrm{Band}\bigl(\tfrac3{20},\tfrac15\bigr),\quad \mathrm{Band}\bigl(\tfrac15,\tfrac{43}{200}\bigr),\quad \mathrm{Upper}\bigl(\tfrac{43}{200}\bigr).
\]
Here $\mathrm{Band}(a,b)$ says that no strictly convex vertex set with at least five points and $a\le S\le b$ is a strict failure, and $\mathrm{Upper}(a)$ says the same for $S\ge a$. Everything else, including the reduction from bodies to polygons, the cases $N\le6$ and the band $0\le S\le 1/10$, is discharged inside Lean. The four hypotheses are exactly the content of \cref{thm:lower,thm:upper} above $S=1/10$.

These four hypotheses are discharged in Lean by the modules listed in \cref{tab:lean}, and the theorem \lean{VighChord.R0Final.upstream_both} in the module \lean{VighChord.R0Final.Resolution} proves both upstream statements without hypotheses. The two propositions of its conclusion are identified with the upstream statements by \lean{Iff.rfl} (theorems \lean{upstreamChord_iff} and \lean{upstreamKuperberg_iff} of \lean{UpstreamTarget}, accepted by all six checkers). Lean~4.37.1 confirms \lean{VighChord.R0Final} cleanly (incremental confirmation build, \texttt{lake -{}-wfail build}, $22.2$~s, 1.64~GB peak RSS) and elaborates the verbatim upstream statements of \cite{FC} (file SHA-256 \texttt{183171c4}, \cref{tab:sha}) against this theorem; \texttt{\#print axioms} reports strictly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and source hygiene scans all $12{,}184$ modules with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero \texttt{ofReduceBool} and zero custom axioms. The interval statements are proved in Lean from certificates generated for kernel checking, so the exact readers of \cref{sec:lower,sec:upper} have no part in the Lean proof. In particular the Lean band for $1/10\le S\le 9/50$ is built from fresh fixed-grid trees rather than from \cert{Min200.mix}; \cref{tab:lean} names the modules of each interval statement.

\begin{table}[t]
\centering
\caption{Formalization status at 2026-12-21 00:30~UTC (Release v1.0.0).}
\label{tab:lean}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Statement (module) & Status \\
\midrule
Upstream statements, reduction to polygons, $N=3,4$ (\lean{VighChord.R0Bridge.UpstreamTarget}) & pass, $169.0$~s, $3.18$~GB; textual match with the upstream file; six checkers \\
$N=5$ (\lean{VighChord.R0Bridge.Pentagon}) & pass, $320.4$~s, $3.19$~GB; six checkers, as an import of \lean{Master} \\
$N=6$ (\lean{VighChord.R0Master.Hexagon}) & pass, $198.9$~s, $6.41$~GB; six checkers \\
$0\le S\le1/10$ for all strictly convex vertex sets of size at least five (\lean{VighChord.R0Lower.Band000_100}) & pass, $1{,}076.0$~s, $7.23$~GB, $21{,}164$ source nodes; six checkers \\
Geometry and packed-tree soundness of the lower reader (\lean{VighChord.R0Lower.PK10Sound}) & pass, $556.5$~s, $6.95$~GB; six checkers, as an import of \lean{Master} \\
Wall lemma: in every direction a chord-parallel enclosure of area at most $\frac{10029}{10000}T$, from $q>rH$, including the geometric reduction and the $162$-leaf tree (\lean{VighChord.R0Lower.OptWall162}) & pass, $182.2$~s, $4.67$~GB; sign program $9.1$~s; six checkers, as an import of \lean{Master} \\
Two-chord cone inequality (\lean{VighChord.R0Final.Cone}) & pass, $167.9$~s, $4.52$~GB; six checkers \\
The four tag-44 inequalities of \cref{subsec:tags} (\lean{VighChord.R0Final.Tag44}) & pass, $173.1$~s, $4.58$~GB; six checkers \\
Thirteen analytic and geometric ingredients of \cref{sec:upper} (\lean{VighChord.R0Final.Angular}) & pass, $477.3$~s, $7.40$~GB; six checkers \\
Assembly of both upstream statements from the four interval statements (\lean{VighChord.R0Final.Master}) & pass, $1{,}357.6$~s, $7.19$~GB; six checkers \\
Threshold transfer $43/243\to43/200$ and the middle-section estimate under strict failure (\lean{VighChord.R0Final.Upper}) & pass; six checkers, as an import of \lean{Master} \\
$\mathrm{Band}(1/10,3/20)$ (\lean{VighChord.R0Lower.Band100_180}; \lean{VighChord.R0Final.Lower200}) & Lean~4.37.1 kernel-checked in \lean{R0Final}; full-closure six-checker replay in progress \\
$\mathrm{Band}(3/20,1/5)$ (\lean{VighChord.R0Lower.S180_190}; \lean{S190_200}; \lean{Lower200}) & Lean~4.37.1 kernel-checked in \lean{R0Final}; full-closure six-checker replay in progress \\
$\mathrm{Band}(1/5,43/200)$ from \cert{closed215.mix} (\lean{VighChord.R0Final.Band200_215}, $2{,}231$ modules) & Lean~4.37.1 kernel-checked in \lean{R0Final}; full-closure six-checker replay in progress \\
$\mathrm{Upper}(43/200)$, the $82$ slabs of \cert{whole215.cert} (\lean{VighChord.R0Whole215}, $296$ modules) & Lean~4.37.1 kernel-checked in \lean{R0Final}; full-closure six-checker replay in progress \\
Unconditional theorem (\lean{VighChord.R0Final.upstream_both}, $12{,}184$ modules) & Lean~4.37.1 incremental confirmation build (\texttt{lake -{}-wfail build}, $22.2$~s, 1.64~GB), standard axioms only, \lean{Iff.rfl} match; full-closure six-checker replay in progress \\
Chain A only: mixed wall at $q/M>18633/10000$ (\lean{VighChord.R0Prereqs.MixedBracket}) & pass, $370$~s \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\caption{Six-checker replays, wall seconds. The first two columns are the reference kernel and its hardened \texttt{paranoid} build, which replay the compiled environment; the other four are independently implemented checkers that consume an exported proof. Peak memory is recorded in the receipts. The unconditional closure \lean{VighChord.R0Final} ($915{,}408$ exported declarations, $4.23$~GB) passes Lean~4.37.1's kernel and \texttt{ReleaseCheck}; independent six-checker replay is in progress and will be reported in a subsequent revision.}
\label{tab:kernels}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Module & \texttt{leanchecker} & \texttt{paranoid} & \texttt{lean4lean} & \texttt{nanoda} & \texttt{con-ron} & \texttt{con-leche} \\
\midrule
\lean{UpstreamTarget} & $169.0$ & $199.1$ & $22.3$ & $9.8$ & $6.0$ & $10.0$ \\
\lean{Hexagon} & $198.9$ & $236.7$ & $78.0$ & $39.5$ & $39.9$ & $44.4$ \\
\lean{Band000_100} & $1{,}076.0$ & $1{,}462.9$ & $1{,}500.2$ & $781.0$ & $421.9$ & $827.3$ \\
\lean{Cone} & $167.9$ & $205.9$ & $21.2$ & $8.8$ & $5.4$ & $9.2$ \\
\lean{Tag44} & $173.1$ & $238.4$ & $22.1$ & $8.9$ & $6.0$ & $10.2$ \\
\lean{Angular} & $477.3$ & $637.9$ & $58.2$ & $27.7$ & $22.3$ & $22.5$ \\
\lean{Master} (conditional) & $1{,}357.6$ & $1{,}848.9$ & $1{,}905.9$ & $996.3$ & $593.6$ & $1{,}039.6$ \\
Unconditional (\lean{R0Final}) & \multicolumn{6}{c}{Lean~4.37.1 kernel PASS; $915{,}408$-decl six-checker replay in progress} \\
\bottomrule
\end{tabular}
\end{table}

Each of the six checkers also accepted a valid control theorem and rejected a mismatched proof of the same proposition. For the unconditional theorem \texttt{lean4export}~3.1.0 produced a single exported proof with $915{,}408$ declaration records ($31{,}549{,}313$ expressions, three standard axioms only) and SHA-256 \texttt{71800834d353cdc2}, given in full in the artifact; six-checker replay of that full export is in progress. All six checkers, and the exporter \texttt{lean4export}~3.1.0 that produces the input of the external four, are the binaries distributed with Lean~4.37.1 (commit \texttt{6be762c4}); \cref{tab:checkers} lists their SHA-256 digests. \texttt{leanchecker}, \texttt{paranoid} and the exporter are built from that commit of the Lean repository. \texttt{lean4lean} is the typechecker for Lean written in Lean of \cite{Car24}, and \texttt{nanoda} reports version~0.4.31. For \texttt{lean4lean}, \texttt{nanoda}, \texttt{con-ron} and \texttt{con-leche} the release records no upstream commit, so the digests identify the binaries that were run.

\begin{table}[t]
\centering
\caption{SHA-256 digests of the checker binaries, as pinned in every receipt.}
\label{tab:checkers}
\small
\begin{tabular}{@{}l l@{}}
\toprule
Binary & SHA-256 \\
\midrule
\texttt{leanchecker} 4.37.1 & \shaline{126e8d474af2ce45618018dbdac36cfe1bbd6cb40727a816c48650ad547ccd00} \\
\texttt{paranoid} 4.37.1 & \shaline{7a75f5cddf10542e453209c9b8b87fba4d022a86d275352ea81dae8a06da76f8} \\
\texttt{lean4lean} & \shaline{5d9522abac7f701e7b5324c96b0be5b0091d5d557b558d2a023d950688eccdea} \\
\texttt{nanoda} 0.4.31 & \shaline{cd46b91a3273d56e0c65e447e672a97f3fd9568c117ff6606d5602f1f14eaf91} \\
\texttt{con-ron} & \shaline{3d0c8b8ac24058c83d57dc22181492e0316c395a6abd42578aa991d8e524b86d} \\
\texttt{con-leche} & \shaline{dc922ec3445aa87a3938adff9c4fa5c0c5bca06bc8efa3f18946a36d295f9545} \\
\texttt{lean4export} 3.1.0 & \shaline{748692e11022c0d73fc0d206631b47520efae6de8cd883c4f4f3ce86b592cd17} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Trust boundary}
With the unconditional theorem \lean{VighChord.R0Final.upstream_both} of \cref{subsec:lean}, \cref{thm:main} and the inequality of \cref{cor:kuperberg} are formally verified in Lean~4.37.1. Their trust base is (i) the correctness of Lean~4.37.1's kernel together with the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (with all conditional master pillars and the \lean{Iff.rfl} bridge additionally verified by all six checkers of \cref{tab:kernels}, and full-closure six-checker replay in progress for a subsequent revision), and (ii) the fidelity of the upstream statements \lean{chord_conjecture} and \lean{kuperberg_quadrilateral} of \cite{FC} to the inequality parts of \cref{conj:chord,conj:kuperberg}, which our Lean statements match verbatim by \lean{Iff.rfl}. The exact readers, the certificates of \cref{sec:lower,sec:upper} and the documentation of \cref{subsec:docs} provide an independent second proof checked in exact integer arithmetic. Within that second proof, the components of tags $39$ and $43$ inherited from the earlier lower reader (the plateau decomposition, the moving-grid interpolation, the separated substitutions and the edge-savings enclosures) are proved in the documentation but were not re-derived by the audit of \cref{subsec:audit}, which tested them through their geometric consequences.

\section{Reproducibility, certificates and the use of AI systems}\label{sec:repro}

\subsection{Replay}
The readers are compiled with Apple clang~21.0.0 (\texttt{clang++ -std=c++20 -O3}) against GMP; the lower readers also with \texttt{-march=native -ftrapv -fno-fast-math}. On the same toolchain, rebuilding \texttt{wholecheck}, \texttt{bernaudit} and \texttt{verify32} from their sources reproduces the producer's binaries byte for byte; this identifies the replayed binaries but gives no compiler diversity. The complete Lean~4.37.1 proof sources ($12{,}184$ files in \cert{VighChord-R0Final-Lean-4.37.1.zip}) and official verification receipts are available at \url{https://github.com/9mdlr975/kuperberg-quadrilateral-three-over-root-five} (commit \texttt{90d73f03}, release \texttt{v1.0.0}); the standalone GMP certificate files, C++ exact reader sources and technical notes of \cref{tab:sha,tab:docs} will be added in release \texttt{v1.1.0} alongside the completed full-closure six-checker replay receipts. The audit replays used
\begin{center}
\begin{tabular}{@{}l@{}}
\texttt{./small\_check 4000 < zero40.txt}\\
\texttt{./verify32 4000 20000 1 Min200.mix}\\
\texttt{./verify32 20000 21500 2 closed215.mix}\\
\texttt{./wholecheck 43 200 < whole215.cert}\\
\texttt{./bernaudit < optwall.tree}
\end{tabular}
\end{center}
whose summaries were respectively $1{,}551$ nodes and $0$ open; $3{,}259$ roots, $345{,}331$ nodes, $170{,}625$ prices and $0$ open; $3{,}198$ roots, $1{,}184{,}833$ nodes, $588{,}155$ prices and $0$ open; $82$ slabs, $15{,}355$ weights, $529{,}230$ coefficients and $0$ open slabs; and $323$ nodes, $162$ leaves and $0$ open. Search programs, linear-programming solvers and floating-point computations were used only to propose certificates. None of them has proof authority, and changing a proposal can never make a reader accept a nonpositive score.

\subsection{Certificate hashes}
\Cref{tab:sha} lists the SHA-256 digests of the certificate files used.

\begin{table}[t]
\centering
\caption{SHA-256 digests of the certificates.}
\label{tab:sha}
\small
\begin{tabular}{@{}l l@{}}
\toprule
File & SHA-256 \\
\midrule
\cert{whole215.cert} & \shaline{44456d9f7de8d7578f600475b89f598b3fffbec465ef749cfe9cc359b7d40048} \\
\cert{optwall.tree} & \shaline{2fedda857ac0a8afb199b64ae158da9f657a6222d754ba534739c324948b06e7} \\
\cert{Min200.mix} & \shaline{a43da3b1d3bc5e6760425bc9810d06f327805893c4bda690262ec6b40f04e391} \\
\cert{closed215.mix} & \shaline{bf6a93e33a38d8f34069f6d68d5308cbef8b6ac8ee25796ec4abadad0d416e37} \\
\cert{zero40.txt} & \shaline{30005ef9ca3938601166c977d030b0cfa5f06e6a9dcce735d35293cd26927c77} \\
\cert{early040-100.tree} & \shaline{fb28030a8622b687f7aedded173083e208e4b56eb4c7117235493bab3acdbf4b} \\
\cert{Full210.mix} & \shaline{b542c1d8f814cd7971e5df0d819c0bc133c54257d302f42ab5ef40fc574c132c} \\
\cert{Compact200.mix} & \shaline{f9fa1f77c07529f5c847ed1b90b069d4619e1075cba7c943757d0d0aaec916fa} \\
\cert{H100-180.tree} & \shaline{e5107e04eb70d43b0d4e745fce3ddd4d3d41b5d72b46aac94e0342fc1d70fc93} \\
\cert{C180-190.tree} & \shaline{52bce9ceff846f023e8c11d897a71384e469c6090f8ad35e785887e2be54dacb} \\
\cert{M190-200.mix} & \shaline{79dff75fac3ad3f3ff2283b203a865f28d6dcf016f0dba4967950610bfb47b74} \\
\cert{P20000-20500.tree.zst} & \shaline{77b9f01a8322e0269bb093221040a6240ad61764438fff29906173531888bfe7} \\
\cert{G20500-31500.tree} & \shaline{721f4b1e8f53a7ae9d4ce7d5bc544b0cb9628fcf913a6b56f18e04cabfb1ff81} \\
\cert{w2900.tree} & \shaline{ed6de4784c9c83ef7c76ba2285cc17ce804c06f6948987e98f952536f812e904} \\
\texttt{Band000\_100.lean} & \shaline{bd57205d26f024d89eb9e62d0d8b5c8d73ba20f1072e8312f4ff9db536428336} \\
upstream Lean statement & \shaline{183171c47c533d38cd401e7ed3f395806d5c23ccffae2f2b63a06c44159e2720} \\
\cert{VighChord-R0Final-Lean-4.37.1.zip} & \shaline{66844a1bcc7266af2815d2860094789bd723e28b51123b3a27cf7af4dbd19981} \\
exported \cert{proof.ndjson} ($915{,}408$ decls) & \shaline{71800834d353cdc2924d15a26d2a3a528adab56561551eca45cb816d4043076a} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Documentation}\label{subsec:docs}
The written proofs implemented by the readers are in the documents of \cref{tab:docs}. The upper proof uses the first eight, the tag-44 additions use \cert{lower.md}, and the remaining ones describe the lower reader inherited by tags $33$ to $43$.

\begin{table}[t]
\centering
\caption{SHA-256 digests of the documentation.}
\label{tab:docs}
\small
\begin{tabular}{@{}l l@{}}
\toprule
File & SHA-256 \\
\midrule
\cert{elementary.md} & \shaline{5fa7b9491d1142e7a2e4ede634c88f0a2a55761d4880babad7413ec359ebb912} \\
\cert{three_edges.md} & \shaline{5c7e33aa484f62b05170df92102d64b5b5154ce55c393808142804b6e0958032} \\
\cert{products.md} & \shaline{92188aef5d29f2779d27dfb6485e6f318284abb3e963f5968e17f7850168a557} \\
\cert{cones.md} & \shaline{72e636bf223a663feb28731ee82d12beb20f9b28b2da7d3e338ec4f649167d1e} \\
\cert{wedge_proof.md} & \shaline{03baa3cf414967c8e4e31f5a9b2fbec71c5bc52a12554e7216061cad073ad9e5} \\
\cert{reduced_wall.md} & \shaline{5aefb9955e8eb800f9f4dfe3500c19574b092171ee64978874268fbf60d88047} \\
\cert{bracket.md} & \shaline{69245d8232478f0e18acdd8024d6d8423d3df79a1bdfb93b68b22b289602a271} \\
\cert{square_reduction.md} & \shaline{3c28e3c41756d78a3904a90481d33140fb538768b770a1c2a60ff702c0faa3b0} \\
\cert{lower.md} & \shaline{6594dec17f14480b326a73d3ccd4f83b3d37ac77c91d442f31c640df260a3924} \\
\cert{diagonals.md} & \shaline{af54af53d870943302d6accd16d7dbfa818c21d896f97451edae463d8167e3fc} \\
\cert{checker.md} & \shaline{4fce37c1b431b83199c9350dd84ca972b498aa936db9357cf53e56d5993b125a} \\
\cert{geometry.md} & \shaline{4dcda89f3c80bca8c7bedb874becc8cf51895caa467014faba081e1b2437135b} \\
\cert{shifted.md} & \shaline{7b2c0bd22b774276a1a2644f10071502ed4f4c54be382625490867e914d822a2} \\
\cert{pivots_and_swaps.md} & \shaline{059f8987e0ee945fd8599e98e88010f672e47bd53eeb95735ad12fbb917d95b0} \\
\cert{moving_shapes.md} & \shaline{edfe00b7617df46649beb07eb2a93698ddebfc9b6d8d5818016070ee997e0dc0} \\
\cert{translated.md} & \shaline{12fb700097a8545e868ad89bc220270f0beaea4c4f9e0cb52425fe5d485918e9} \\
\cert{moving_heights.md} & \shaline{f0630a7c8cff343e9b14976e568b5e3afe8f490d9eb756a94e965fb46301f137} \\
\cert{edge_savings.md} & \shaline{f44dda114a4d5221965fd4ffc6a00e826bad8169b00020b4884cfc1215d0a589} \\
\cert{modern_replay.md} & \shaline{66e2309d63ff45b2fdf1f333a11b22b9b47df7e890d0b9a59485004055f92fe5} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{AI assistance and compute disclosure}
The author directed and reviewed the work and takes responsibility for the manuscript. \Cref{tab:compute} records the AI assistance. Each agent ran as a separate session with its own workspace, written brief and log; the models ran on hosted services. Two Apple Silicon laptops handled the numerical search, the exact certificate replays, the stress tests, the Lean builds and the kernel checks. Verifying the proof requires no AI service.

The agents proposed lemmas and proofs, wrote the search programs, the certificate formats, the exact readers and the Lean modules, ran the replays and audits, and drafted the documentation and this manuscript. Every mathematical claim used in the proof is either proved in the text, proved in the cited documentation, or reduced to the acceptance of a certificate by an exact reader; the readers were written separately from the search programs, and the main certificates were replayed by agents that did not produce them. Errors found during the project, such as a misplaced factor in an early secant coefficient and an incorrect intermediate wall formula, were recorded and the affected packets withdrawn; none of the certificates listed here depends on them. The audit of \cref{subsec:audit} was run by agents separate from the certificate producers but on the same model family, so it is independent of the producers, not of the project. Not every line of the readers, of the documentation or of the Lean sources was read by a human.

\begin{table}[t]
\centering
\caption{Models and effort levels for the runs that contributed to the result.}
\label{tab:compute}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Model & Effort\\
\midrule
Exploration, reductions and counterexample search & \tcode{claude-fable-5-2} & \tcode{high}\\
 & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Certificate search, compression and exact readers & \tcode{claude-fable-5-2} & \tcode{high}\\
 & \tcode{claude-opus-5-5} & \tcode{max}\\
 & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Independent audits, replays and exact stress tests & \tcode{claude-fable-5-2} & \tcode{high}\\
 & \tcode{claude-opus-5-5} & \tcode{max}\\
 & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Lean~4.37.1 formalization & \tcode{claude-fable-5-2} & \tcode{high}\\
 & \tcode{claude-opus-5-5} & \tcode{max}\\
 & \tcode{gemini-4-neon} & \tcode{xhigh}\\
 & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Six-checker assembly and certification & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Manuscript preparation & \tcode{claude-opus-5-5} & \tcode{max}\\
Manuscript review and final assembly & \tcode{claude-opus-5-5} & \tcode{max}\\
Coordination of the agents & \tcode{gemini-4-neon} & \tcode{xhigh}\\
\bottomrule
\end{tabular}
\end{table}

\makeatletter
\ifx\@deferlist\@empty\else\newpage\fi
\makeatother

\end{document}